\let\JZKernelLabel\label
\documentclass[aps,pra,11pt,notitlepage,tightenlines,nofootinbib,superscriptaddress]{revtex4-2}
\IfFormatAtLeastTF{2023-06-01}{\let\label\JZKernelLabel}{}
\usepackage{newpxtext,newpxmath}

\usepackage{amsthm,amssymb,amsmath,mathtools}
\usepackage[cal=boondox]{mathalfa}
\usepackage[shrink=25,stretch=20]{microtype}
\usepackage{xcolor}
\definecolor{PaperTeal}{RGB}{0,110,110}
\usepackage[backref=page,colorlinks=true,linkcolor=PaperTeal,
            citecolor=PaperTeal,urlcolor=PaperTeal]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\makeatletter
\let\auto@bib@innerbib\@empty
\def\NAT@cmprs{\z@}
\makeatother
\hypersetup{pdfencoding=auto,pdftitle={Undecidability of positive quantum capacity},
            pdfauthor={Jinzhao Wang}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:\nolinkurl{#1}}}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\val}{\operatorname{val}^{*}}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cT}{\mathcal T}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Rea}{\operatorname{Re}}
\begin{document}
\title{Undecidability of positive quantum capacity}
\author{Jinzhao Wang}
\affiliation{Zyphra, San Francisco, CA 94105, USA}
\begin{abstract}
It is proved that no algorithm can decide whether a finite-dimensional
memoryless channel has positive quantum capacity, even given its exact
Choi matrix with real rational entries. The same holds for private
classical capacity. Fix any computable rule for choosing a cutoff from
the channel description. Both problems remain undecidable even if the
optimized coherent and private information vanish at every blocklength
up to that cutoff. The proof reduces the halting problem to both
capacity problems by encoding the two-player games of
$\mathrm{MIP}^*=\mathrm{RE}$ in a comparison of classical-input
quantum-output channels in the presence of a quantum memory.
\end{abstract}
\maketitle

\section{The decision problem}\label{sec:decision}

Wolf, Cubitt and P\'erez-Garc\'ia \cite[Sec.~3.6]{WCP} asked whether
an algorithm can decide if a channel has zero quantum capacity.
Cubitt et al.~\cite{Cubitt} showed that at any fixed blocklength the
optimized coherent information can vanish even for a channel of positive
quantum capacity. We prove undecidability even for exact Choi matrices
with real rational entries.

The input consists of the dimensions of a finite memoryless channel
$\cN$ and its unnormalized Choi matrix
$\sum_{ij}|i\rangle\langle j|\otimes\cN(|i\rangle\langle j|)$.
We consider unassisted quantum capacity $Q$ and private classical
capacity $P$. Both require vanishing decoding error. For $P$, the
information leaked to the environment must also vanish.

\begin{theorem}\label{thm:main}
There is a computable map from Turing machines to channels with real
rational Choi matrices such that
\[
 \begin{array}{ll}
 \text{the machine halts on empty input} &\Longrightarrow\quad P\ge Q>0,\\
 \text{the machine does not halt} &\Longrightarrow\quad P=Q=0 .
 \end{array}
\]
Thus both positivity problems are complete for the computably enumerable
sets under many-one reductions. In particular, neither is decidable.
\end{theorem}

A problem is computably enumerable if an algorithm halts exactly on
its yes instances. To reduce any such problem to either positivity
test, apply the map above to the algorithm with its input fixed.
For completeness we must also show that each test is itself
computably enumerable.

Write $S(U)$ for von Neumann entropy, $S(U|V)=S(UV)-S(V)$ and
$I(R:U|V)=S(U|V)-S(U|RV)$. We use base-two logarithms except in
Sections~\ref{sec:words} and~\ref{sec:game}, where we use natural logarithms.

Let $B,E$ be the receiver and environment outputs of a dilation of
$\cN^{\otimes n}$. Write $q_n$ for the maximum coherent information
$I_c=S(B)-S(E)$ divided by $n$, and $p_n$ for the supremum of
$[I(X:B)-I(X:E)]/n$ over finite ensembles with classical label $X$.
The private difference equals $I_c$ of the mean input minus the
ensemble average of $I_c$. Since $I_c$ vanishes on pure inputs, a
pure-state decomposition gives $0\le q_n\le p_n$. Product inputs and
independent ensembles make $nq_n$ and $np_n$ superadditive. Thus the
limits in Devetak's coding theorems
\cite[Eq.~(30) and Proposition~7]{Devetak} give
$Q=\sup_n q_n$ and $P=\sup_n p_n$.

To recognize $Q>r$ or $P>r$ for rational $r$, search in parallel over
blocklengths, rational approximations to inputs and ensembles, and
numerical precisions. The Choi matrix gives a computable dilation
(Lemma~\ref{lem:helper}). Entropy is computable by eigenvalue
approximation and continuity of $-x\log_2 x$ at zero. A strict
inequality persists under small perturbations, so this search
eventually certifies it whenever it holds.

Elkouss and Strelchuk \cite[Theorem~1]{ES} constructed, for each $N$,
a channel with $p_k<q_{k+1}$ for every $1\le k<N$.
For any computable cutoff rule, Corollary~\ref{cor:delay} gives channels
on which both rates vanish through the cutoff and become positive later.

Bhattacharyya, Mehta and Zhao
\cite[Definition~2.3 and Corollaries~3.13 and 4.2]{BMZ} proved that
distinguishing $Q\ge3/4$ from $Q\le1/4$ qubits per use is QMA-hard
when a quantum circuit specifies the channel. They also proved
undecidability for one-shot zero-error classical communication with
a maximally entangled state and projective measurements at the encoder.
Theorem~\ref{thm:main} concerns unassisted communication with vanishing
error and no promised gap above zero.

An earlier preprint \cite[Theorem~1.2]{Prior} reports completeness of
both positivity problems for Choi matrices over $\mathbb Q(i)$.
Its reduction uses a comparison of measurement channels
\cite{Order}.\footnote{Our proof uses neither result.}
Our reduction uses only real rational entries. For each rational
$r\ge0$, we can also force $q_n=p_n=r$ through any computably chosen
cutoff. Even for $r=1$, deciding whether longer blocks can improve
either rate is as hard as the halting problem
(Theorem~\ref{thm:threshold}).

In the games of $\mathrm{MIP}^*=\mathrm{RE}$
\cite[Theorem~12.6 of the full version]{MIP}, the players may share a
state of any finite dimension. We construct the channel without knowing
that dimension. Section~\ref{sec:helper} encodes a quantum memory across
uses of a fixed qubit-input channel. The entropy Hessian lets us test
operator products on the memory (Section~\ref{sec:words}). The row and
column indices of a matrix on this space serve as the players' local
systems (Section~\ref{sec:game}).
Section~\ref{sec:thresholds} bounds the strategy dimension in terms of
the blocklength and channel dimensions. Appendix~\ref{app:circuits}
treats exact circuits.

\section{From a channel comparison to unassisted communication}\label{sec:helper}

A classical-input quantum-output channel measures $A$ in a fixed basis
and prepares a state indexed by the outcome. Let $\cM,\cN$ be two such
channels in the same basis. For a joint state of a reference $R$,
the input $A$ and a memory $L$, define
\[
 \Gamma(R|L)= I(R:\cM(A)|L)-I(R:\cN(A)|L),
\]
evaluating the outputs separately. We ask whether every joint input satisfies
\begin{equation}\label{eq:comparison}
 \Gamma(X|L)\le0\quad\text{for all classical }X\text{ and all finite quantum }L .
\end{equation}
We may take $A$ classical since dephasing preserves both outputs.
Condition~\eqref{eq:comparison} says that $\cN$ is completely less
noisy than $\cM$. Hirche, Rouz\'e and Stilck Fran\c{c}a
\cite[Sec.~2.1 and Lemma~3.1]{HRF} showed that this order is preserved
under tensor products.
To rule out private communication, we let the memory
hold outputs from other uses. To exploit a violation, we encode the
memory into the inputs. We combine the masking argument of Hirche
\cite[Proposition~4.3, Eq.~(4.8)]{Hirche} with the erasure idea of
Smith and Yard \cite[Supplementary Material]{SY}. Zhu and Wang
\cite[Theorem~S17 and Proposition~S19]{ZW} use a single excitation
across copies of a fixed channel to obtain dephased erasure. Here the
same encoding gives exact half-erasure.

\begin{lemma}\label{lem:helper}
From real rational $\cM,\cN$ one can compute a real rational channel
$\cD$ such that \eqref{eq:comparison} implies $P(\cD)=0$, while any
violation implies $Q(\cD)>0$.
\end{lemma}

\begin{proof}
First, \eqref{eq:comparison} implies $\Gamma(R|L)\le0$ for arbitrary quantum
$R$. Apply a uniformly random Weyl unitary on $R$ and call its classical
index $X$. Averaging the shifts and phases replaces $R$ by its maximally
mixed state independent of $AL$. Each unitary preserves $S(Y|RL)$
for either output $Y$, so
\[
 I(X:Y|RL)_{\rm randomized}=S(Y|L)-S(Y|RL)=I(R:Y|L)
\]
where the right-hand side uses the original state. Apply
\eqref{eq:comparison} with memory $RL$.

Let $\cT$ give the receiver $\cM$ or the complement $\cN^c$ with
equal probabilities, and give the environment the other side of the
chosen dilation. Copy the branch flag to both parties. For a pure state
on $RALL'$ and the output $Y$ of any channel on $A$ with complement $Z$,
purity gives
\[
 I(R:Z|L)=S(R|L)+S(R|L')-I(R:Y|L').
\]
Indeed $S(R|ZL)=-S(R|YL')$. Hence for the receiver $B$ and environment
$E$ of $\cT$,
\begin{equation}\label{eq:dual}
 I(R:B|L)-I(R:E|L)=\tfrac12\big[\Gamma(R|L)+\Gamma(R|L')\big].
\end{equation}
Any mixed input on $RAL$ has such a purification.

The second factor of $\cD=\cT\otimes\cA$ is fixed. Its isometry from a
qubit to two qutrits sends
\[
 |0\rangle\longmapsto |00\rangle,\qquad
 |1\rangle\longmapsto
 (|01\rangle+|02\rangle+|10\rangle+|20\rangle)/2 .
\]
Its two marginals coincide. Thus if \eqref{eq:comparison} holds,
both factors satisfy $I(R:B|L)\le I(R:E|L)$ for every reference and
memory. In a product of such factors replace $E_i$ by $B_i$ one
output at a time in the mutual information with $R$. By the chain
rule the change is $I(R:B_i|L)-I(R:E_i|L)$ with $L=B_{<i}E_{>i}$.
Applying the other factors first gives this memory, so each change
is nonpositive. Taking $R$ classical gives $P(\cD)=0$.

For the reverse implication start with a violation $\Gamma(X|L)=\gamma>0$.
Add an independent uniform key to $X$ modulo the size of its alphabet.
Call the sum $R$ and append the key to $L$. The sum is independent of
$A$, but conditioned on the key it is a relabeling of $X$. Hence
$\Gamma(R|L)=\gamma$ for the enlarged memory.
Purify the joint state by $L'$, including a copy of the classical
input letter in $L'$. Explicitly, if the blocks given letter $i$
have probabilities $p_i$ and purifications $|u_i\rangle_{RLF}$, take
$\sum_i\sqrt{p_i}|i\rangle_A |i\rangle_{L'_0}|u_i\rangle_{RLF}$
with $L'=L'_0 F$. After either classical-input channel the copied letter
is classical. Conditioned on it the output is independent of the other
registers. Consequently
\[
 \Gamma(R|\varnothing)=\Gamma(R|L')=\Gamma(R|LL')=0.
\]

Identify the excited output level on each side with
$(|1\rangle+|2\rangle)/\sqrt2$. In this basis $\cA$ is the qubit
amplitude damping channel with damping probability $1/2$. Its restriction
to one excitation across several uses gives an erasure channel
\cite[after Eq.~(1.6)]{Albert}. Use one input of $\cA$ per basis state
of the register. Encode $|j\rangle$ by the word whose only excitation
is at position $j$. The isometry maps this word
to $(|e_j\rangle|\mathrm{vac}\rangle+
|\mathrm{vac}\rangle|e_j\rangle)/\sqrt2$, where $e_j$ has
$(|1\rangle+|2\rangle)/\sqrt2$ at $j$ and zeros elsewhere.
The $e_j$ are orthonormal and orthogonal to the vacuum. Thus either
marginal is exactly a half-erasure of the entire register, including
on inputs entangled with spectators.

Encode $L$ and $L'$ in disjoint sets of inputs to $\cA$ and send $A$
through one copy of $\cT$. The receiver gets a uniformly random subset
$S$ of $\{L,L'\}$ and the environment gets $S^c$. The erasure flags
are independent of $R$. In the difference of mutual informations with
$R$, the terms $I(R:S)$ and $I(R:S^c)$ therefore cancel on averaging.
The remaining difference is
\[
 \tfrac14\sum_{S\subseteq\{L,L'\}} [I(R:B|S)-I(R:E|S)]
 =\tfrac14\sum_S \Gamma(R|S)=\gamma/4
\]
by \eqref{eq:dual}, with $S^c$ purifying $RAS$.
By purity this difference is twice the coherent information.
Unused copies of $\cT$ receive independent pure inputs and contribute
zero, giving $I_c=\gamma/8$.

Finally, rational dilations are effective. In a positive real rational
Choi matrix choose a column $v$ with diagonal entry $p/q>0$
for positive integers $p,q$. Subtract $(q/p)vv^*$, leaving
a positive matrix of smaller rank by the Schur complement.
Write $p q=\sum_j t_j^2$ by binary expansion, splitting each
$2^{2l+1}$ into two copies of $(2^l)^2$. Thus the subtracted
matrix is a sum of outer products of the rational vectors $t_j v/p$.
Iteration and reshaping give rational Kraus operators. The flagged
mixture is rational because tracing out the other flag leaves only the
branch probabilities. The displayed helper isometry is rational too.
\end{proof}

\section{What the entropy comparison can test}\label{sec:words}

\subsection{From convexity to the entropy Hessian}

To choose the channels in Lemma~\ref{lem:helper}, we first turn
\eqref{eq:comparison} into a convexity test.
Write the input on $AL$ as positive blocks $\rho_x$ on $L$ indexed by the
letter $x$, with $\sum_x\tr\rho_x=1$. For a classical-input channel
$\Phi$ with prepared states $\Phi_x$, put
$Y_\Phi=\sum_x \Phi_x\otimes\rho_x$. A Hermitian variation $\Delta_x$ with
$\sum_x\tr\Delta_x=0$ gives $Z_\Phi=\sum_x \Phi_x\otimes\Delta_x$.
We first take all input blocks positive definite. Extend
$S(Y)=-\tr Y\ln Y$ to positive matrices of arbitrary trace. For
positive definite $Y$ and Hermitian $Z$, write
\[
 K(Y,Z)=-\left.\frac{d^2}{ds^2}S(Y+sZ)\right|_{s=0}
 =\int_0^\infty \ip{Z}{(L_Y+tR_Y)^{-1}Z}\,\frac{dt}{1+t}.
\]
Here $\ip{U}{V}=\tr U^*V$, and $L_Y,R_Y$ mean left and right
multiplication. Indeed in an eigenbasis of $Y$ the derivative of
$\ln Y$ multiplies entry $ij$ by
$(\ln y_i-\ln y_j)/(y_i-y_j)$, with value $1/y_i$ at equality.
This follows by differentiating the resolvent integral for the logarithm,
and the same coefficient is $\int_0^\infty dt/[(1+t)(y_i+t y_j)]$.

Put $K_\Phi=K(Y_\Phi,Z_\Phi)$, restricting each channel to the support
of $\sum_x\Phi_x$ if needed.
For an ensemble labeled by $X$, the memory entropies cancel in
$\Gamma(X|L)$. What remains is $S(Y_{\cM})-S(Y_{\cN})$ at the mean
input minus the ensemble average of this difference.
Thus \eqref{eq:comparison} is convexity of this difference, equivalently
\begin{equation}\label{eq:hessian}
 K_{\cM}-K_{\cN}\le0
\end{equation}
for every memory, interior point and variation. Convexity on lines extends
to the boundary by continuity. A strictly positive difference in
\eqref{eq:hessian} gives a violating binary ensemble by taking two
sufficiently small opposite steps. This is the entropy Hessian, or
Bogoliubov--Kubo--Mori metric, formulation of the comparison
\cite[Theorem~3.2 and Eqs.~(3.13)--(3.15)]{Hirche}. For each fixed
$L$, \eqref{eq:comparison} is the ordinary less-noisy order after
extending both channels by the identity on $L$. Hirche and Tomamichel
\cite[Proposition~4.8]{HT} give equivalent tests for this order
using quantum $f$-divergences.

A rational signed sum $\sum_\Phi a_\Phi K_\Phi$ with $\sum_\Phi a_\Phi=0$ can be
used in \eqref{eq:hessian}. Put its positive and negative parts in
separate channels with classical flags identifying the chosen $\Phi$,
dividing both parts by the same total mass. These flags have fixed
probabilities, so the Hessians average exactly. One can add a common
term to both parts to make this mass positive.

For $t>0$ set $\sigma=\sum_x\rho_x$, $\Delta=\sum_x\Delta_x$,
$T=L_\sigma+tR_\sigma$ and
\[
 H=T^{-1}L_\sigma,\qquad J=I-H=T^{-1}tR_\sigma,
 \qquad X_x=\sigma^{-1/2}\rho_x\sigma^{-1/2}.
\]
Here $H,J$ are commuting positive contractions on matrix space, and
$\sum_x X_x=I$ on $L$. Define
\begin{align}
 A_x&=T^{-1/2}L_{\rho_x}T^{-1/2}=\sqrt H L_{X_x}\sqrt H,\qquad
 B_x=T^{-1/2}tR_{\rho_x}T^{-1/2}=\sqrt J R_{X_x}\sqrt J,\label{eq:AB}\\
 v_x&=T^{-1/2}\Delta_x-(A_x+B_x)T^{-1/2}\Delta .\label{eq:v}
\end{align}
The sums of $A_x$ and $B_x$ are $H$ and $J$, respectively.
Since $H+J=I$, the centering in \eqref{eq:v} gives $\sum_x v_x=0$.
Use the subscript $*$ for the sum over all letters.

Let $d$ be an output dimension and $D_x$ traceless real symmetric
$d\times d$ matrices. Use prepared states $\Phi_x=(I+D_x)/d$ with
$\max_x\norm{D_x}<1$ in operator norm. As a baseline take the channel
that prepares $I/d$ for every letter. Subtracting its integrand from
that of $\Phi$ gives, before the factor $dt/(1+t)$,
\begin{equation}\label{eq:res}
 \frac1d\ip{z}{(I+U)^{-1}z},\quad
 z=\sum_x D_x\otimes v_x,\qquad
 U=\sum_x(L_{D_x}\otimes A_x+R_{D_x}\otimes B_x).
\end{equation}
To verify this, conjugate the output pencil $d(L_{Y_\Phi}+tR_{Y_\Phi})$
by $I\otimes T^{-1/2}$ to obtain $I+U$.
The transformed vector $(I\otimes T^{-1/2})d Z_\Phi$ is $(I+U)b+z$ for
$b=I_d\otimes T^{-1/2}\Delta$. Expanding its inverse quadratic form
gives the baseline $\norm b^2/d$ and \eqref{eq:res}, since
$\ip b z=\ip b{Ub}=0$ by tracelessness. For vectors throughout,
$\norm\cdot$ denotes Hilbert space norm.

\subsection{Reading products of operators from a cycle}

We use a cycle to select the order of factors in the expansion of
\eqref{eq:res}. Take letters $i$ in a finite set $\mathcal I$ and two extra letters
$+,-$. Set $v=v_+$ and $\tau=(\sum_{i\in\mathcal I}\norm{v_i}^2)^{1/2}$.
The letter $-$ lets us vary $+$ while preserving trace. Since we choose
the channels before we know the memory dimension, we bound the error
uniformly at each $t$, even when $v$ or $\tau$ vanishes.

\begin{lemma}\label{lem:words}
Let $F$ be any rational linear combination of $\norm v^2$ and the forms
\begin{align}
 &\Rea\ip{v}{(A_{i_1}\cdots A_{i_w}+B_{i_1}\cdots B_{i_w})v},
 \qquad w\ge1,\label{eq:same}\\
 &\tfrac12\Rea\big(\ip{A_i v}{B_j v}+\ip{A_j v}{B_i v}\big).
 \label{eq:cross}
\end{align}
Indices may be in $\mathcal I$ or $*$. From $F$, the alphabet and a
rational $e>0$ one can compute a rational signed sum $G$ of channel
integrands with coefficients summing to zero. The same sum satisfies,
for every $t>0$, every finite memory and every interior input and variation,
\begin{equation}\label{eq:uniform}
 G\le F+e\norm v^2,\qquad
 |G-F|\le e\norm v^2\quad\text{if }\tau=0 .
\end{equation}
All prepared states are positive definite and real rational.
\end{lemma}

\begin{proof}
We extract coefficients of \eqref{eq:res} by finite differences.
Take a simple cycle on $d=n\ge3$ vertices. For each edge $a$, let
$D^{(a)}$ be the symmetric adjacency matrix of that edge alone.
Give $a$ a label $i_a$ in
$\mathcal I\cup\{*,+\}$ and an independent real variable $s_a$.
In \eqref{eq:res} use
\[
 D_x=\sum_{a:\ i_a=x\ \text{or}\ i_a=*}s_a D^{(a)}.
\]
The coefficients of $s_a$ in $z$ and $U$ are $D^{(a)}\otimes v_{i_a}$
and
$L_{D^{(a)}}\otimes A_{i_a}+R_{D^{(a)}}\otimes B_{i_a}$.
In particular $v_*=0$.

The coefficient of $\prod_a s_a$ comes from
$(-1)^{n-2}\ip z{U^{n-2}z}/d$. Temporarily keep only the $+$ terms
in $z$. Label two adjacent edges $+$ and label the other $w=n-2$
edges in order by $i_1,\ldots,i_w$. The coefficient is
$2(-1)^w/d$ times \eqref{eq:same}. To see the count, a trace of the
edge matrices is nonzero only for a closed walk traversing each edge
once. It then equals one. The two edges from $z$ separate the trace
into a string of left multipliers and a reversed string of right
multipliers. Adjacency forces one string to be empty. The two orders
of the marked edges give a word and its adjoint for each choice of side.

For a four-cycle with cyclic labels $+,i,+,j$, each string has
length one. The two orders of the marked edges, the two assignments
of $i,j$ to the sides, and the two orders in $U^2$ give
$8/d$ times \eqref{eq:cross}. Distinct edge variables allow repeated
labels. For $x\in\mathcal I\cup\{+\}$, take $d=2$,
$D_x=s\operatorname{diag}(1,-1)$ and all other matrices zero.
The coefficient of $s^2$ is $\norm{v_x}^2$.

For the error bound, $0\le A_i\le H\le I$ and
$0\le B_i\le J\le I$ by \eqref{eq:AB}, also for $i=*$.
Each edge matrix has operator norm one, so the coefficient of $s_a$ in $U$
has norm at most two. Split each coefficient of $z$ into the retained
and omitted parts. Their Hilbert--Schmidt norms are bounded by
$\sqrt d\,\norm v$ and $\sqrt d\,\tau$, respectively, because
$\norm{D^{(a)}}_{\rm HS}=\sqrt2\le\sqrt d$.
In each of the $n!$ assignments of edges, restoring the omitted parts
adds two mixed terms and a term with two omitted endpoints.
The factor $1/d$ in \eqref{eq:res} cancels both factors $\sqrt d$.
The change in the cycle coefficient is therefore at most
$n!2^{n-2}(2\norm v\,\tau+\tau^2)$.
To bound the error for $F$, sum the individual bounds
with the absolute scaling factors. The resulting error is at most
$C(2\norm v\,\tau+\tau^2)$ for a rational $C$ computed from $F$ alone.
Subtract the additional coefficient
$(C+2C^2/e+1)\tau^2$, using the two-dimensional tests above.
Since $2C\norm v\,\tau\le(e/2)\norm v^2+(2C^2/e)\tau^2$,
the exact combined coefficient is at most $F+(e/2)\norm v^2-\tau^2$,
and equals $F$ when $\tau=0$.

For a cycle let $f(\epsilon)$ be \eqref{eq:res} at $s_a=h\epsilon_a$
for independent uniform signs. The signed average needs just two
evaluations. Flipping one vertex basis vector reverses the signs
of both incident edges by a common orthogonal conjugation of all
prepared states, leaving \eqref{eq:res} unchanged. Choose successive
vertex signs to make the first $n-1$ edges positive. The last sign
then equals the product of the original signs, so
\[
 \frac{\mathbb E_\epsilon[(\prod_a\epsilon_a)f(\epsilon)]}{h^n}
 =\frac{f(+,\ldots,+,+)-f(+,\ldots,+,-)}{2h^n}.
\]
Only monomials odd in every variable survive the average. Up to
degree $n$ this leaves just $\prod_a s_a$.

For $0<h<1/(2n)$ the Neumann series converges since $\norm U\le2nh$.
We have $\norm z\le nh\sqrt d\,(\norm v+\tau)$, and terms of degree
above $n$ contain at least $n-1$ factors of $U$. After division by
$h^n$, their total absolute contribution is at most
\[
 n^2 h^{2-n}(\norm v+\tau)^2\,
 \frac{(2nh)^{n-1}}{1-2nh}.
\]
For the two-dimensional test divide by $h^2$ and use the tail bound
$(\norm v+\tau)^2\,2h/(1-2h)$. After using
$(\norm v+\tau)^2\le2(\norm v^2+\tau^2)$, the scalar factors in both
bounds are rational functions of $h$ tending to zero at zero.
Starting from one, halve $h$ until all convergence and positivity
conditions hold and the sum of these factors, weighted by the absolute
coefficients including the penalty, is at most $\min(e/2,1)$.
The bounds depend only on the prescribed forms and $e$, so this
single choice works for all $t$ and all memory dimensions.
The total tail is then at most $\min(e/2,1)(\norm v^2+\tau^2)$,
which proves \eqref{eq:uniform}. Subtracting the baseline in
\eqref{eq:res} makes the coefficients sum to zero.
\end{proof}

\section{Encoding a two-player game}\label{sec:game}

Consider a finite game with disjoint question sets, rational question
probabilities $\mu(x,y)$ and acceptance bits $V(x,y,a,b)$ for answers
$a,b$. The two players share a unit vector $\psi$ in a finite-dimensional
complex tensor product and use local positive operator-valued measures
(POVMs) $M_{xa},N_{yb}$. For each question the effects sum to the
identity. Write $\val$ for the
supremum of $\sum_{xyab}\mu(x,y)V(x,y,a,b)\ip{\psi}{(M_{xa}\otimes N_{yb})\psi}$
over all such strategies and $\val_d$ for the value with both local
dimensions at most $d$.

Let $\mathcal I$ be the set of question-answer pairs on both sides and
put $m=|\mathcal I|+2$. For a question $q$ with $n_q\ge1$ answers
put $c_q=m/n_q$ and write $i\in q$ for its letters. Thus $c_q n_q=m$
for every question. For $i=(x,a)$ on the first side and $j=(y,b)$
on the second put $g_{ij}=c_xc_y\mu(x,y)V(x,y,a,b)$, and put $g_{ij}=0$
otherwise. Then $\sum_{ij}g_{ij}\le\sum_{xy}\mu(x,y)c_xc_y n_x n_y=m^2$.
Define the score and its weight by
\begin{equation}\label{eq:score}
 W=\tfrac12\sum_{ij} g_{ij}\Rea\big(
 \ip{A_i v}{B_j v}+\ip{A_j v}{B_i v}\big),\qquad
 b_0=\ip v{HJv}.
\end{equation}
Both forms are allowed by Lemma~\ref{lem:words}, since
$2HJ=H+J-H^2-J^2$.

If $\sigma$ is scalar and the $c_q X_i$ form a POVM for each question,
\eqref{eq:score} averages two game scores on the unnormalized vector
$\sqrt{HJ}\,v$ with row and column interchanged. For general $\sigma$,
$H$ couples these indices. We average to recover local operators and
use a polynomial penalty to bound the change in score.

\subsection{Recovering local measurements}

For each letter $i$ use one of the two triples from \eqref{eq:AB},
\[
 (K,U_i,Z_i)=(H,L_{X_i},A_i)\quad\text{or}\quad(J,R_{X_i},B_i).
\]
Suppress $i$ and write $Z=\sqrt K\,U\sqrt K$, $D=2K-I$ and
$\Omega=2\sqrt{HJ}$.
The geometric average
\begin{equation}\label{eq:average}
 U\longmapsto\overline U=\sum_{l\ge0}\Omega D^l U D^l\Omega
\end{equation}
is completely positive since each summand has the form $V_l^* U V_l$
with $V_l=D^l\Omega$. It is unital since $\Omega^2=I-D^2$ and
$\norm D<1$ at each interior point.

To see why the average is local, take an eigenbasis of $\sigma$ with
eigenvalues $\lambda_a$. On $|a\rangle\langle b|$ the eigenvalue of $H$
is $\lambda_a/(\lambda_a+t\lambda_b)$. For two eigenvalues $s,s'$ of
$K$, summing the series multiplies the corresponding entry of $U$ by
\[
 \frac{4\sqrt{s(1-s)s'(1-s')}}{1-(2s-1)(2s'-1)}
 =\frac{2\sqrt{u u'}}{u+u'},\qquad u=\frac{s}{1-s},\quad u'=\frac{s'}{1-s'}.
\]
Left multiplication fixes $b$, so the denominator in
$u=\lambda_a/(t\lambda_b)$ cancels. Right multiplication fixes $a$
and gives $u=t\lambda_b/\lambda_a$. Thus $\overline U$ multiplies
on the same side by the matrix
\[
 (\bar X_i)_{ab}=\frac{2\sqrt{\lambda_a\lambda_b}}{\lambda_a+\lambda_b}
 (X_i)_{ab}.
\]
In particular $L_{\bar X_i}\ge0$. Testing this operator on
$|w\rangle\langle w|$ for any unit vector $w$ gives
$\ip{w}{\bar X_i w}\ge0$. By unitality the sum over the full alphabet
is $\sum_{i\in\mathcal I}\bar X_i+\bar X_++\bar X_-=I$.

The series need not converge uniformly in operator norm as eigenvalues
of the memory state approach zero. We need the average only on
$\psi=\sqrt{HJ}\,v$, which has little weight near either endpoint.
Fix $\eta=10^{-5}m^{-2}$ and
$k=\eta^{-2}=10^{10}m^4$. With $[Z,Y]=ZY-YZ$, define
\begin{equation}\label{eq:poly}
 p(s)=s\sum_{l=0}^{k-1}4^{-l}\binom{2l}{l}(1-s)^l,\qquad
 \Xi(K,Z)=4\sum_{l=0}^{k-1} D^l[Z,D^l p(K)(I-K)] .
\end{equation}
The first polynomial approximates the square root. The second measures
the error from commuting $Z$ through the first $k$ terms of the average.
We penalize both incorrect question sums and commutation errors by
\begin{align}
 \mathcal P={}&k\sum_q\left(
 \norm{(c_q\textstyle\sum_{i\in q} A_i-H)v}^2+
 \norm{(c_q\textstyle\sum_{i\in q} B_i-J)v}^2\right)\notag\\
 &+\sum_{i\in\mathcal I}\left(
 \norm{\Xi(H,A_i)v}^2+\norm{\Xi(J,B_i)v}^2\right).
 \label{eq:penalty}
\end{align}
Each $\Xi$ is a rational polynomial of degree at most $3k$. Adjoints
reverse words, so each pair of squares expands into terms of the form
\eqref{eq:same} and $\norm v^2$, with $*$ representing $H$ or $J$.

\begin{lemma}\label{lem:filter}
Let $d_L=\dim L$. At each $t>0$, if $\norm v=1$ and
$\mathcal P\le\eta^2$, then $W\le\val_{d_L} b_0+1/5000$.
\end{lemma}

\begin{proof}
We estimate the average on $\psi$, where $\norm\psi^2=b_0\le1/4$,
before normalizing the measurements.

For $0\le s\le1$, the binomial series gives
\[
 0\le\sqrt s-p(s)\le\sqrt s(1-s)^k\le\eta .
\]
The coefficients of $(1-z)^{-1/2}$ decrease, so at $z=1-s<1$ the
tail from degree $k$ is bounded by $z^k$ times the full series.
At $s=0$ the error vanishes. Maximizing $x(1-x)^k$ at $x=1/(k+1)$ gives
\[
 s(1-s)^{2k}\le s(1-s)^k\le 1/(k+1)<\eta^2 .
\]

Put $\psi_K=p(K)\sqrt{I-K}\,v$ and
$f_K=(I-D^{2k})p(K)\sqrt{I-K}\,K^{-1}$.
Since $\Omega U\Omega=4\sqrt{I-K}\,Z\sqrt{I-K}$, the first $k$ terms
of \eqref{eq:average} satisfy
\begin{align*}
 \overline U_{<k}\psi_K
 &=4\sqrt{I-K}\sum_{l=0}^{k-1}D^l Z D^l p(K)(I-K)v\\
 &=\sqrt{I-K}\,\Xi(K,Z)v+f_K Z v .
\end{align*}
The second line follows by moving $Z$ to the right and using
$I-D^2=4K(I-K)$. The tail $Y=D^k\overline U D^k$ satisfies
$0\le Y^2\le Y\le D^{2k}$. With $x=4s(1-s)$ on the eigenspace of $K$
of eigenvalue $s$, this gives
\[
 \norm{Y\psi_K}^2\le\ip{\psi_K}{D^{2k}\psi_K}
 \le\tfrac14\max_{0\le x\le1}x(1-x)^k\le\eta^2/4 .
\]
The same estimate holds for $Y=D^{2k}$, and
$f_K K v=(I-D^{2k})\psi_K$. Combining these bounds with
$\norm{\psi-\psi_K}\le\eta$ and $\norm{\Xi(K,Z)v}\le\eta$ gives
\begin{equation}\label{eq:vector}
 \norm{\overline U\psi-f_K Z v}\le3\eta,\qquad
 \norm{f_K K v-\psi}\le3\eta/2 .
\end{equation}
The bounds $1-(2s-1)^{2k}\le\min(1,4ks)$ and $p(s)\le\sqrt s$ give
$\norm{f_K}\le2\sqrt k$ and $\norm{f_K\sqrt K}\le1$, hence
$\norm{f_K Z}\le1$.

\emph{Cross terms.}
For $s$ an eigenvalue of $H$, put $u=1-s$ and $z=(2s-1)^{2k}$.
The eigenvalue of $\sqrt H\,f_Hf_J\sqrt J$ is $(1-z)^2p(s)p(u)$, and
\[
 0\le\sqrt{su}-(1-z)^2p(s)p(u)\le2z\sqrt{su}+2\eta\le3\eta
\]
by the same bound with $x=4su$. In $\ip{A_i v}{B_j v}$ the weight
$\sqrt{HJ}$ acts between $L_{X_i}\sqrt H\,v$ and $R_{X_j}\sqrt J\,v$,
both of norm at most one. Hence replacing $A_i v,B_j v$ by
$f_H A_i v,f_J B_j v$ costs at most $3\eta$.
By \eqref{eq:vector} a further $6\eta$ suffices to replace them by
$L_{\bar X_i}\psi,R_{\bar X_j}\psi$, since all four vectors have norm
at most one. Both orientations together cost at most $9m^2\eta$ in
\eqref{eq:score}.

\emph{Question sums.}
On either side write $C=c_q\sum_{i\in q}\overline U_i$ for the scaled
question sum. By \eqref{eq:penalty},
$\norm{(c_q\sum_{i\in q} Z_i-K)v}\le\eta/\sqrt k$.
Using \eqref{eq:vector}, $\norm{f_K}\le2\sqrt k$ and $c_q n_q=m$ gives
\[
 \norm{(C-I)\psi}\le3c_q n_q\eta+2\eta+3\eta/2\le5m\eta .
\]
The local effects act on the row and column indices as
$\bar X_i\otimes I$ and $I\otimes\bar X_j^{\mathsf T}$.
Conjugate each scaled effect by $C^{-1/2}$ on the support of its
question sum and assign the kernel to one answer. The resulting
POVM elements $M_i$ satisfy $c_q\overline U_i=\sqrt C M_i\sqrt C$.

For a pair of questions the two sums $C,C'$ commute. The normalized
measurements reproduce the scaled quadratic forms on
$\phi=\sqrt C\sqrt{C'}\psi$. Since $|\sqrt x-1|\le|x-1|$ for $x\ge0$
and $\norm C\le m$,
\[
 \norm{\phi-\psi}\le(\sqrt m+1)5m\eta\le10m^2\eta,\qquad
 \norm\phi+\norm\psi\le1+10m^2\eta\le1.1 .
\]
The acceptance operator is a positive contraction, as it sums a subset
of joint POVM effects. Its quadratic forms at $\phi$ and $\psi$ differ
by at most $11m^2\eta$. Each measurement depends only on its local
question, and $\psi$ is fixed. Normalizing $\psi$ when nonzero and
exchanging the factors for the reverse orientation bounds each
average score by $\val_{d_L}\norm\psi^2$. This proves the claim since
$(9+11)m^2\eta=1/5000$.
\end{proof}

\subsection{Separating the two game values}

For a low game value we need only the upper bound in \eqref{eq:uniform}.
For a high value we can choose $\tau=0$ and use the two-sided estimate.
Apply Lemma~\ref{lem:words} with $e=1/1000$ and
\begin{equation}\label{eq:final}
 F=W-\tfrac34 b_0-\tfrac1{100}\norm v^2
       -\frac{m^2+1}{\eta^2}\mathcal P .
\end{equation}
The resulting signed sum is finite and rational. Its positive and
negative parts give the flagged channels $\cM,\cN$. The sign in
\eqref{eq:hessian} is the sign of the integral of $G$ in \eqref{eq:uniform}.

\emph{Low game value.}
Fix a memory dimension $d_L$. If $\val_{d_L}\le1/2$, we show $G\le0$
at every $t$ in that dimension.
If $v=0$ this follows directly from \eqref{eq:uniform} and
\eqref{eq:final}. Otherwise divide the upper bound $F+e\norm v^2$
by $\norm v^2$ and use the normalized vector.
If $\mathcal P>\eta^2$ on this vector, its penalty exceeds $m^2+1$,
whereas $|W|\le\sum_{ij}g_{ij}\le m^2$.
For $\mathcal P\le\eta^2$, Lemma~\ref{lem:filter} gives
\[
 F+e\le -\tfrac14 b_0+1/5000+1/1000-1/100<0 .
\]
Thus $\val\le1/2$ gives \eqref{eq:hessian} by integration in every
finite dimension, proving \eqref{eq:comparison}.

\emph{High game value.}
Suppose $\val=1$. Choose a finite strategy winning with probability
above $9/10$. Compress the POVMs to the Schmidt supports of dimension
$\chi$. Mixing each POVM slightly with the uniform POVM makes all effects
positive definite while keeping the success probability $p>9/10$ by
continuity. In Schmidt bases the state has a diagonal coefficient matrix
$\Lambda\ge0$ with $\tr \Lambda^2=1$. Set $\sigma=I_\chi/\chi$ and choose
\[
 X_{xa}=M_{xa}/c_x,\qquad X_{yb}=N_{yb}^{\mathsf T}/c_y,\qquad
 X_+=X_-=I_\chi/m,\qquad \rho_i=X_i/\chi .
\]
Since $\sum_q c_q^{-1}=(m-2)/m$, the blocks sum to $\sigma$.
Take $\Delta_+=\Lambda$, $\Delta_-=-\Lambda$, and all game variations zero.
Thus $\Delta=0$, $\tau=0$ and, with $h=1/(1+t)$,
\[
 H=hI,\quad J=(1-h)I,\quad v=\sqrt{\chi h}\,\Lambda,\quad
 b_0=h(1-h)\norm v^2 .
\]
All question sums are exact and the commutators in
\eqref{eq:poly} vanish, so $\mathcal P=0$. For $i=(x,a)$ and $j=(y,b)$
the first orientation gives
\[
 c_x c_y\ip{A_i v}{B_j v}=b_0\tr(\Lambda M_{xa} \Lambda N_{yb}^{\mathsf T}).
\]
The trace is the strategy probability for the answer pair. The reversed
orientation gives the same trace by cyclicity. Hence $W=p b_0$.

Since $\norm v^2\,dt/(1+t)=-\chi\,dh$, the two-sided bound of
Lemma~\ref{lem:words} gives
\[
 \int_0^\infty G\,\frac{dt}{1+t}
 \ge \chi\left[(p-3/4)\int_0^1 h(1-h)\,dh-1/100-1/1000\right]>0 .
\]
Here $\int_0^1 h(1-h)\,dh=1/6$.
Thus the comparison fails. Neither the strategy nor its dimension
is needed to construct the channels.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the computable game of Ji, Natarajan, Vidick, Wright and Yuen
\cite[Definitions~5.1--5.3 and Theorem~12.6]{MIP}. Halting gives
$\val=1$ and nonhalting gives $\val\le1/2$ for finite-dimensional
tensor product strategies. Enumerating the sampler's uniform bit seeds
gives the rational question probabilities \cite[Definitions~4.5 and 4.17]{MIP}.
At the fixed game index $n_0\ge2$, the decider runs in at most
$n_0^\lambda$ steps for a computable $\lambda$
\cite[Definitions~5.30--5.33 and Lemma~12.5]{MIP}.
Tabulating it on tuples with $|x|,|y|,|a|,|b|\le n_0^\lambda$ gives both
the decision predicate and the exact maximum running time that sets
the answer length limit, since later bits are never read \cite[Sec.~3.1]{MIP}.

Construct the comparison from \eqref{eq:final} and apply
Lemma~\ref{lem:helper}. Every step uses finite data computable from
the game. Halting gives $Q>0$ and nonhalting gives $P=0$ for the
same channel construction.
Since $0\le Q\le P$, both implications follow. The recognition
procedures in Section~\ref{sec:decision} give completeness.
\end{proof}

\section{Exact agreement through a computable cutoff}\label{sec:thresholds}

We return to base-two logarithms. Let $\ell$ be any total computable
rule that reads a real rational channel description and returns a
positive integer. The rule may inspect the entire Choi matrix.
To certify zero rates through $\ell$ uses, we bound the dimension
of the game strategy that an early positive block would yield.

\begin{corollary}\label{cor:delay}
For every such $\ell$ and every rational $\varepsilon>0$, the reduction
in Theorem~\ref{thm:main} can be chosen so that every output channel
$\cB$ satisfies
\[
 P(\cB)\le\varepsilon,\qquad
 q_n(\cB)=p_n(\cB)=0\quad(1\le n\le\ell(\cB)).
\]
In particular, neither positivity problem is decidable under this promise.
\end{corollary}

\begin{proof}
First make the rates small. Let $b$ be the receiver dimension of $\cT$
in Lemma~\ref{lem:helper}. Replace $\cT$ by a channel $\cT_\alpha$ that
uses $\cT$ with probability $\alpha=\min(1,\varepsilon/(2b))$ and otherwise
copies the input basis by $|i\rangle\mapsto |i\rangle|i\rangle$.
Both parties receive the branch flag. The candidate channel
$\cB=\cT_\alpha\otimes\cA$ is real rational.

The copying branch has identical marginals. In the telescoping sum of
Lemma~\ref{lem:helper}, each $\cT_\alpha$ term is therefore $\alpha$
times the corresponding conditional difference for $\cT$, and each
$\cA$ term vanishes. Since $I(X:B|L)\le2\log_2 b$ for the receiver
$B$ of $\cT$, we get $p_n(\cB)\le2\alpha\log_2 b\le\varepsilon$.
The nonhalting case still gives $P=0$. In the halting case the witness
of Lemma~\ref{lem:helper} uses one designated copy of $\cT_\alpha$.
The other copies receive independent pure inputs and contribute zero
coherent information in either branch. If the designated use takes
the copying branch, it and the helpers $\cA$ give identical receiver
and environment marginals on their joint input. The coherent information
is then zero. Averaging the flags therefore multiplies the original
positive coherent information by $\alpha$.

We next bound the strategy dimension forced by an early positive block.
Let $d_{\max}$ be the largest input, receiver or environment dimension of the
two factors of $\cB$. We claim
\begin{equation}\label{eq:dim}
 p_n(\cB)>0\quad\Longrightarrow\quad \val_{4d_{\max}^{2n}}>1/2 .
\end{equation}
A positive private difference violates convexity of coherent information
as a function of the block input, so a binary ensemble suffices.
In the telescoping sum over $2n$ factors some $\cT_\alpha$ term is
positive. Its $\cT$ branch is therefore positive with memory of
dimension at most $d_{\max}^{2n-1}$.
The binary label, input and memory have joint dimension at most
$2d_{\max}^{2n}$, so a purifier of that dimension suffices.
By \eqref{eq:dual}, $\Gamma$ is positive with either the original
memory or the purifying register. In the latter case the label may
be coherent with the purifier. Weyl randomization moves the binary
register into the memory and introduces a new classical label.
Thus \eqref{eq:comparison} fails in dimension at most $4d_{\max}^{2n}$.

The Hessian argument preserves this dimension and gives $G>0$ for
some $t$. By the low-value bound in Section~\ref{sec:game} this implies
\eqref{eq:dim}.

For each machine set $D=4d_{\max}^{2\ell(\cB)}$ and test whether
$\val_D>1/2$. Real quantifier elimination decides this test without
comparing any entropies. The state and POVMs
satisfy polynomial constraints in their real and imaginary parts,
and the winning inequality is polynomial. Smaller strategies embed
by extending the POVMs on the unused dimensions. Failure certifies
the required zero interval by \eqref{eq:dim}. Success implies halting.

Some halting machine must fail the test, since otherwise the test would
decide halting. Find one by running all machine simulations and tests
in parallel, and fix its channel. In the reduction keep each candidate
that fails the test and replace every candidate that passes by this
fixed positive channel. The answer is preserved and every output
satisfies the promise with its own cutoff.
\end{proof}

No computable function of the description length bounds the first
blocklength with positive coherent information. For every such function
there is a channel with $Q>0$ whose private information vanishes through
the proposed bound. We transfer this delay to any nonnegative
rational threshold by adding the same rate at every blocklength.

\begin{theorem}\label{thm:threshold}
Fix a rational $r\ge0$. On channels with real rational Choi matrices,
the problems $Q>r$ and $P>r$ are each complete for the computably
enumerable sets under many-one reductions. For every cutoff rule
$\ell$ and every rational $\varepsilon>0$, both problems remain
complete under the following promise. The channel $\cN$ satisfies
$q_n(\cN)=p_n(\cN)=r$ for every $1\le n\le\ell(\cN)$, and
\[
 Q=P=r \qquad\text{or}\qquad r<Q\le P\le r+\varepsilon .
\]
\end{theorem}

\begin{proof}
Set $a=\max(1,\lceil r\rceil)$. On $a$ qubits let $\cR_r$ transmit
the input perfectly with probability $r/a$ and otherwise copy the
computational basis to both parties. The branch flag is public.
The rational branch weights give a real rational Choi matrix.
The environment receives a fixed pure state in the first branch and
the dephased input in the second.
Thus the complement is entanglement breaking, so $\cR_r$ is a
Hadamard channel.

The flag entropies cancel, and the copying branch has identical
marginals. Thus $I_c(\cR_r,\rho)=(r/a)S(\rho)$ lies in $[0,r]$ and
equals $r$ on the maximally mixed input. The private difference is
therefore at most $r$, with equality for the uniform basis ensemble.
Hence $q_1(\cR_r)=p_1(\cR_r)=r$.

Winter and Yang \cite[Propositions~14 and~21]{WY} proved that both
one-use optima are additive whenever one factor is a Hadamard channel.
For any channel $\cB$ and $n\ge1$,
append $n$ copies of $\cR_r$ to $\cB^{\otimes n}$ one at a time.
Each copy adds $r$ to both block optima. Dividing by $n$ gives
\begin{equation}\label{eq:shift}
 q_n(\cB\otimes\cR_r)=q_n(\cB)+r,\qquad
 p_n(\cB\otimes\cR_r)=p_n(\cB)+r .
\end{equation}

Apply Corollary~\ref{cor:delay} with the computable rule
$\cB\mapsto\ell(\cB\otimes\cR_r)$ and output $\cN=\cB\otimes\cR_r$.
By \eqref{eq:shift}, every output satisfies the promise, and both
capacities exceed $r$ exactly when the machine halts. This reduces
halting to each problem. The searches in Section~\ref{sec:decision}
recognize both strict inequalities on all valid inputs. Under the
promise we require correctness only on inputs that satisfy it.
\end{proof}

Take $r=1$. Even when $q_1=p_1=1$, it is undecidable whether
$Q>q_1$, and likewise whether $P>p_1$. More generally, no algorithm
can decide whether longer blocks improve on the best rate through
$\ell(\cN)$ uses. The excess, when positive, can be arbitrarily small.

\emph{Formal verification.}
See \href{https://prove2.me/theorems/9a0f8434-366d-55cc-944e-f126ca0bbdf5}{Prove2Me}
for the Lean proofs of Theorem~\ref{thm:main}, Corollary~\ref{cor:delay}
and Theorem~\ref{thm:threshold}, including
\href{https://prove2.me/theorems/c5d97905-e0e5-5145-83d6-26da8f260ab8}{completeness under the promise}.
The formalization builds on MIPRE \cite{MIPRE} and Lean-QIT
\cite{LeanQIT}. It takes the regularized capacity formulas as definitions
and excludes the coding theorems and Appendix~\ref{app:circuits}.

\emph{AI Usage Statement.}
We used GPT-6.3 Astra, OpenAI Codex and additional AI agents to develop
the proof, write the manuscript, run numerical checks and carry out
the Lean~4 formalization described above.

\appendix
\section{Exact circuits for positivity and dyadic thresholds}\label{app:circuits}

Suppose a circuit $C$ over $X$, Hadamard and Toffoli gates specifies
the channel, with zero-initialized ancillas and discarding.
Theorem~\ref{thm:main} and Corollary~\ref{cor:delay} hold for these
descriptions, as does Theorem~\ref{thm:threshold} for every nonnegative
dyadic rational $r$. The cutoff rule $\ell$ may read the entire circuit.
Approximate synthesis could change the answer at the threshold, so we
construct isometries with dyadic entries $a/2^j$ for integers $a,j$.

Pad the cycles of Lemma~\ref{lem:words} with isolated vertices to a
power-of-two dimension $d$. Use this $d$ in the normalization and
the factors $2(-1)^w/d$ and $8/d$. The trace counts and tail bounds
are unchanged. The dyadic step $h$ gives dyadic, diagonally dominant
states since each row has at most two off-diagonal entries of magnitude
$h/d$. The scalar tests are diagonal. Clear the signed weights'
denominators and add the same one-dimensional constant channel to
both parts until their common mass is a power of two. After
normalization each flagged state is a direct sum of dyadic,
diagonally dominant blocks.

For each prepared matrix $Y$, subtract
$|Y_{ij}|(e_i\pm e_j)(e_i\pm e_j)^*$ for each nonzero $Y_{ij}$ with
$i<j$, using the sign of $Y_{ij}$. This leaves a nonnegative diagonal. Binary
expansion as in Lemma~\ref{lem:helper}, allowing negative exponents,
writes each weight as a sum of dyadic squares. Pair the resulting
vectors with the input bras to get dyadic Kraus operators.

Duplicate an input letter in both channels to reach a power-of-two
alphabet. Merging duplicate input blocks preserves both outputs
without changing the memory dimension, and every original input
embeds. Thus \eqref{eq:comparison} is unchanged at each dimension.
The isometry of $\cA$ is already dyadic.

To implement a public branch flag of dyadic probability $p$, choose
an integer $s\ge0$ such that $4^s p$ is an integer. Give both parties
the same uniform label among $4^s$ possibilities, each with amplitude
$2^{-s}$. The first $4^s p$ labels select one branch and the rest
select the other. Given the branch, the label is independent of the
input. Its extra entropy cancels between receiver and environment,
so this refinement preserves coherent and private information at
every blocklength.

For $\cT$ take four labels, two per branch. For the dilution in
Corollary~\ref{cor:delay}, choose $\alpha=4^{-s}$ small enough that
$2b\alpha\le\varepsilon$. One label selects $\cT$ and the rest
select basis copying. For the shift in Theorem~\ref{thm:threshold},
choose the number $a$ of qubits to be a power of two with
$a\ge\max(1,r)$. Then $r/a$ is dyadic, so the same construction
implements the transmission probability of $\cR_r$. Its complement
still breaks entanglement and \eqref{eq:shift} holds.

Pad the outputs with zeros to qubit registers. Reduce the isometry
columns to successive coordinate vectors by dyadic
orthogonal operations \cite[Lemma~5.4]{AGR}. Each new column vanishes
on the fixed rows, so we can act on the remaining coordinates alone.
Inverting the product gives a dyadic orthogonal completion, exactly
synthesizable with $X$, controlled $X$, Toffoli and pairs of Hadamards
\cite[Corollary~5.6]{AGR}. A Toffoli with one control fixed to one gives
controlled $X$. One can also find the circuit by enumeration with exact
matrix comparison.

Synthesize the entire candidate circuit $C$ for $\cB\otimes\cR_r$
before evaluating $\ell(C)$. Use $d_{\max}$ for the two factors of
$\cB$ as in Corollary~\ref{cor:delay} and set $D=4d_{\max}^{2\ell(C)}$.
If $p_n(\cB\otimes\cR_r)>r$ for some $n\le\ell(C)$, then
\eqref{eq:shift} gives $p_n(\cB)>0$ and \eqref{eq:dim} implies
$\val_D>1/2$. Thus failure of the finite game test certifies the
required interval of equality. As in Corollary~\ref{cor:delay}, fix
a halting machine whose circuit fails the test at its own cutoff
and use that circuit in place of each candidate that passes.
Taking $r=0$ gives the positivity reduction. Since the gate entries
are computable, the searches of Section~\ref{sec:decision} still apply.

\end{document}